\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{amsthm}
\usepackage{xcolor}
\definecolor{linkblue}{rgb}{0.07,0.26,0.56}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}

\hypersetup{
  pdftitle={Microwave Reflection from a Finite Josephson Barrier at the Schmid Transition},
  pdfauthor={Jiaxu Wen}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\renewcommand{\Re}{\RePart}
\renewcommand{\Im}{\ImPart}

\begin{document}

\title{Microwave Reflection from a Finite Josephson Barrier at the Schmid Transition}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 31 December 2026}

\begin{abstract}
We determine the infrared reflection of a weak microwave voltage packet from a Josephson junction terminating a lossless, finite-bandwidth $LC$ line in its zero-offset ground state. We take the infinite-line limit before lowering the carrier frequency at fixed fractional bandwidth and bounded rescaled spectral density. For every fixed positive finite Josephson energy and capacitance, the reflected waveform converges in relative energy norm to that of an open circuit for $R>R_Q=h/(4e^2)$ and a short for $R<R_Q$. At $R=R_Q$, whole-period phase fluctuations and Cooper-pair transfers both survive. They bound the magnitude of the return in the incident mode strictly below unity. We derive complementary noise weights per infrared octave, finite-length charge-variance and quench-overlap bounds, and a vanishing bound for lifted well parity as $R_Q/R$ approaches unity on discrete and continuous Ohmic thermal circles.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

Consider a single-port microwave reflection measurement: a weak, narrowband voltage wave packet travels down a lossless linear transmission line of characteristic impedance $R$ and reflects from a Josephson junction with finite Josephson energy $E_J>0$ and finite capacitance $C>0$ [$E_C=e^2/(2C)$] terminating the line at node~$0$. The far end of the line is open, the system is prepared in its zero-offset ground state, and the line supports a single acoustic mode with a fixed finite ultraviolet cutoff $\omega_b$. Does the reflected packet return with the reversed voltage of a short circuit ($r=-1$), the unreversed voltage of an open circuit ($r=+1$), or an intermediate amplitude as its carrier frequency $\Omega$ decreases toward zero?

Across the quantum resistance $R_Q=h/(4e^2)$, the conventional Schmid phase diagram predicts an open end for $R>R_Q$, a short circuit for $R<R_Q$, and a line of critical responses at $R=R_Q$. For one-port microwave scattering in a continuum line, these opposite limiting signs and the exponentially small transmon slip scale were formulated in Ref.~\cite{Houzet2023} (Eqs.~(1)--(5), (9)--(16), and (23)), while coherent versus inelastic scattering in continuum impurity models was analyzed in Ref.~\cite{Burshtein2023} (Eqs.~(4), (11), (52)--(56), and (90)--(95)). At the critical line $R=R_Q$, boundary conformal field theory provides exact precedents for an intermediate scattering amplitude, current rotation, and fractional phase correlations~\cite{Callan1994,Lukyanov2007}, and recent studies have investigated the resilience of that critical line and its discrete integer-height realizations~\cite{Paris2024,Paris2026} as well as charge- versus flux-biased low-energy spectra~\cite{Giacomelli2023,Giacomelli2025}.

At the same time, several distinct theoretical readings have challenged this picture for finite-capacitance, finite-cutoff circuits: arguments based on a nonvanishing cosine expectation and a current-step angle commutator have questioned the existence of an insulating phase~\cite{Murani2019,Altimiras2023}; numerical renormalization group and truncated functional flows have suggested a capacitance-induced short-circuit region extending into $R>R_Q$~\cite{Masuki2021,Daviet2023} (see also Refs.~\cite{Sepulcre2022,Masuki2022}); finite-frequency chain-qubit analyses track shifted resonances rather than the resolved infrared packet sign~\cite{Krasin2026}; and a recent Monte Carlo study of discrete Ohmic actions introduced a binary well-parity order parameter to locate a shifted critical line above $\alpha=R_Q/R=1$~\cite{Capone2026}. Finite-temperature resistive transport and two-lead photonic heat measurements probe separate observables outside the zero-temperature reflection protocol~\cite{LevyYeyati2024,Subero2025}.

We derive the packet response directly from the finite-barrier Hamiltonian. We use the dimensionless conductance
\begin{equation}
  \alpha = \frac{R_Q}{R}, \qquad R_Q = \frac{h}{4e^2},
  \label{eq:alpha-def}
\end{equation}
for an explicit open-ended $LC$ ladder terminated by a Josephson junction and capacitance $C$, using exact imaginary-time inequalities and passive scattering bounds. Full technical details are collected in the Supplemental Material: Part~I (Secs.~1--14, local Eqs.~(1)--(56)) contains the strict-side derivation ($R\neq R_Q$), and Part~II (Secs.~1--15, local Eqs.~(1)--(52)) contains the critical and parity derivation ($R=R_Q$ and Ohmic ring models).

To state the main reflection result precisely, adopt the $e^{-i\omega t}$ convention and let $r(\omega)=V_{\rm out}/V_{\rm in}$ be the linear reflection coefficient at node~$0$ [Fig.~\ref{fig:port}(a)]. Consider a normalized incident spectral energy distribution $W(\omega)\ge 0$, $\int W(\omega)\,d\omega=1$, supported on $[\Omega(1-\varepsilon),\Omega(1+\varepsilon)]$ for a fixed fractional half-width $0<\varepsilon<1/2$, with bounded rescaled profile
\begin{equation}
  0 \le W(\omega) \le \frac{M_p}{\varepsilon\Omega},
  \label{eq:profile-bound}
\end{equation}
for fixed $M_p>0$. Fix arbitrary finite circuit parameters $0<E_J,C,l,c<\infty$. Take linear response in the zero-offset ground state, then the infinite-line limit $L\to\infty$, and finally the infrared carrier limit $\Omega\downarrow 0$. (On a large finite line with exponential resolution $\epsilon_{\rm res}$, the mode spacing $\Delta_L\simeq\pi/(L\sqrt{lc})$ must satisfy $\Delta_L\ll\epsilon_{\rm res}\ll\varepsilon\Omega\ll\Omega\ll\omega_b$, and the pulse and readout must finish before the far-end echo returns.)

\begin{theorem}[Infrared reflection trichotomy]
\label{thm:trichotomy}
Let $\sigma=+1$ for $0<\alpha<1$ ($R>R_Q$) and $\sigma=-1$ for $\alpha>1$ ($R<R_Q$). In the order of limits above:
\begin{enumerate}
  \item[\textup{(i)}] For $R\neq R_Q$, for every fixed $0<\varepsilon<1/2$ and bounded profile~\eqref{eq:profile-bound}, and then as $\varepsilon\downarrow 0$,
  \begin{align}
    \int W(\omega)\, r(\omega)\,d\omega &\longrightarrow \sigma,
    \label{eq:strict-amp} \\
    \int W(\omega)\bigl(|r(\omega)-\sigma|^2 + 1 - |r(\omega)|^2\bigr)\,d\omega &\longrightarrow 0.
    \label{eq:strict-norm}
  \end{align}
  \item[\textup{(ii)}] For $R=R_Q$ ($\alpha=1$), there exists a circuit-dependent constant $p=\min(p_v,p_t)>0$ such that, for every fixed $0<\varepsilon<1/2$ and profile bound $M_p$, with $b_p=4\varepsilon/(13\pi M_p)$,
  \begin{align}
    \liminf_{\Omega\downarrow 0}\inf_{|u|=1}\int W(\omega)\,|r(\omega)-u|^2\,d\omega &\ge 4p^{2/b_p},
    \label{eq:crit-norm} \\
    \limsup_{\Omega\downarrow 0}\left|\int W(\omega)\,r(\omega)\,d\omega\right| &\le 1 - 2p^{2/b_p} < 1.
    \label{eq:crit-amp}
  \end{align}
\end{enumerate}
\end{theorem}

\begin{figure}[tbp]
  \centering
  \includegraphics[width=\columnwidth]{port.pdf}
  \caption{(a) The $L$-cell line is open at the far end. At node~0 the junction and capacitance $C$ are in parallel. (b) Normalized voltage ($v_o$, circles) and pair-transfer ($t_o$, squares) weights per infrared octave, Eq.~\eqref{eq:octave-weights}. Capped bars at $R=R_Q$ indicate bounds on limiting values; their heights are schematic.}
  \label{fig:port}
\end{figure}

The first term in~\eqref{eq:strict-norm} detects a sign reversal even for a lossless waveform. At criticality Eq.~\eqref{eq:crit-amp} excludes a unit return at any constant phase. The gap depends on the fractional width. Coherent waveform distortion and inelastic scattering can both reduce the overlap.

A summary of the reflection signs, critical bounds and well-parity result appeared on 14 December 2026 (UTC) in the Torchbearer research catalog~\cite{catalog}. Here we give the microscopic proofs, the resolution criterion, quantitative bounds on two quench overlaps, and a joint asymptotic test of the reported parity fits.

\section{Microscopic Circuit, Port Relation, and Frequency Resolution}
\label{sec:port}

\subsection{Hamiltonian, zero-offset sector, and spectral measures}
\label{subsec:hamiltonian}

We model the transmission line as an $L$-cell $LC$ ladder with series inductance $l>0$, shunt capacitance $c>0$ at nodes $j=1,\dots,L$, open beyond node~$L$, and a Josephson junction with shunt capacitance $C>0$ at node~$0$ [Fig.~\ref{fig:port}(a)]. With reduced flux quantum $\varphi_0=\hbar/(2e)$, $J=E_J/\hbar$, and computational source charges $p_j$ ($I_j=\dot p_j$), the flux-gauge Hamiltonian is
\begin{equation}
  \begin{aligned}
  H(p) &= \sum_{j=0}^{L}\frac{(Q_j+p_j)^2}{2C_j}-E_J\cos(\Phi_0/\varphi_0)\\
       &\quad+\sum_{j=1}^{L}\frac{(\Phi_j-\Phi_{j-1})^2}{2l},
  \end{aligned}
  \label{eq:ham}
\end{equation}
where $\Phi_j$ and $Q_j$ are conjugate flux and charge, $C_0=C$ and $C_{j>0}=c$ (Supplemental Material, Part~I, Sec.~1, Eq.~(1)). Simultaneous translation of \emph{all} node fluxes by a flux quantum, $\Phi_j\mapsto\Phi_j+2\pi\varphi_0$, is identified with phase factor $+1$, while all relative flux coordinates $\Phi_j-\Phi_{j-1}$ are real. This defines the zero-offset sector: the total charge $Q_\Sigma=\sum_{j=0}^L Q_j$ has spectrum $2e\mathbb{Z}$, so the pair-number operator $N_\Sigma=Q_\Sigma/(2e)$ takes integer values and changes by $\pm 1$ under the Josephson cosine. Freezing $N_\Sigma$ to a single eigenvalue would suppress tunneling; keeping the full integer spectrum preserves tunneling while keeping the far end open throughout, with no dc flux-bias shunt substituted~\cite{Giacomelli2025}.

A remote balanced drive, such as $p_m=-p_{m+1}$ on an adjacent pair of distant nodes, injects zero instantaneous total offset and operates strictly inside the zero-offset sector. Any static source vector of zero sum is removable by the periodic unitary gauge factor $\exp(ip\cdot\Phi/\hbar)$. A general static source vector reduces by this gauge to $p'_j=C_j(\sum_i p_i)/(C+Lc)$, and evaluating $H(p')$ in the real unperturbed ground state bounds the static charge-stiffness Hessian by $D_L\mathbf{1}\mathbf{1}^t$ with $0\le D_L\le (C+Lc)^{-1}$. The balanced drive uses sector-preserving matrix elements. The current-step argument in Ref.~\cite{Altimiras2023} (Eqs.~(5)--(8) and App.~D) instead involves a real angle, whose multiplication need not preserve a periodic sector.

Looking down the bare line from node~$0$ (excluding $C$), adding one cell recursively gives $Y_{j+1}(s)=[sl+(sc+Y_j(s))^{-1}]^{-1}$ with $Y_0=0$. For $\Re s>0$, the $L\to\infty$ admittance and bare driving-point impedance are
\begin{equation}
  Y(s) = \frac{\sqrt{1+(s/\omega_b)^2}-s/\omega_b}{R}, \qquad
  Z_0(s) = \frac{1}{P(s)},
  \label{eq:bare-Y}
\end{equation}
with $P(s)=sC+Y(s)$, $R=\sqrt{l/c}$, $\omega_b=2/\sqrt{lc}$, and the square root positive on $s>0$. Sufficient conditions extending the strict-side results to more general lossless finite-band dispersions are given in Supplemental Material, Part~I, Sec.~12.2.

In the interacting $L$-cell ground state (unique by positivity of the heat kernel on the cylinder), the node-$0$ driving-point impedance $Z_L(s)=V_0/I_0$ (with $V_0=Q_0/C$ at zero source) has the exact positive-real Lehmann representation
\begin{equation}
  Z_L(s) = \frac{D_L}{s} + \int_0^\infty \frac{s\,d\rho_L(u)}{s^2+u^2}, \qquad
  \rho_L = \sum_{j>0}\frac{2|V_{0j}|^2}{\hbar\nu_j}\delta_{\nu_j},
  \label{eq:Z-lehmann}
\end{equation}
where $\nu_j=(E_j-E_0)/\hbar>0$, $V_{0j}=\langle 0|V_0|j\rangle$, and $D_L=C^{-1}-\rho_L(\mathbb{R}_+)\ge 0$ (Supplemental Material, Part~I, Sec.~1, Eq.~(3)). Including $D_L$, the total spectral mass is $C^{-1}$, and $D_L\le (C+Lc)^{-1}\to 0$ as $L\to\infty$.

A complementary positive spectral measure arises from a flux shift restricted to the cosine, $-E_J\cos[(\Phi_0+A)/\varphi_0]$. Because a constant $A$ is removed by translating all fluxes $\Phi_j\mapsto\Phi_j-A$---a unitary transformation inside the zero-offset sector---differentiating twice at $s=0$ yields an exact cancellation between the diamagnetic contact term and the static current susceptibility: $B_L(0)=E_J\langle\cos\phi\rangle/\varphi_0^2-\chi_{I_J I_J}(0)=0$, where $\phi=\Phi_0/\varphi_0$ and $I_J=(E_J/\varphi_0)\sin\phi$. Consequently, the phase-drive admittance $D_{J,L}(s)=B_L(s)/s$ has \emph{no} $1/s$ stiffness pole and satisfies
\begin{align}
  D_{J,L}(s) &= \sum_{j>0}\frac{2|(I_J)_{0j}|^2}{\hbar\nu_j}
  \frac{s}{s^2+\nu_j^2} \nonumber \\
  &= P_L(s)\bigl[1 - P_L(s) Z_L(s)\bigr],
  \label{eq:DJ-identity}
\end{align}
with $P_L(s)=sC+Y_L(s)$ and total spectral mass at most $E_J/\varphi_0^2$ (Supplemental Material, Part~I, Sec.~1, Eq.~(4)). In particular, $0\le Z_L(s)\le P_L(s)^{-1}$ for real $s>0$.

Equation~\eqref{eq:DJ-identity} separates static coherence from infrared transport. Subtracting the static correlator while retaining the cosine contact as an independent pole would double-count that static term for this drive~\cite{Murani2019}. Conversely, a positive pair-transfer expansion yields, at every impedance $R$ and for every $\tau>0$ (Supplemental Material, Part~I, Eq.~(47)),
\begin{equation}
  \langle\cos\phi\rangle \ge \frac{E_J}{8E_C}\,e^{-E_J\tau/\hbar}
  \bigl(1 - e^{-4E_C\tau/\hbar}\bigr).
  \label{eq:cos-bound}
\end{equation}
At $E_J=E_C$, taking $\tau=\hbar/(4E_C)$ gives $\langle\cos\phi\rangle>0.0615$ even on the open side $R>R_Q$. Thus a nonzero static cosine expectation neither implies a short circuit nor conflicts with an open infrared response.

\subsection{Input--output relation, passivity, and resolution}
\label{subsec:port-passivity}

Inside the passband $0<\omega<\omega_b$, set $k=2\arcsin(\omega/\omega_b)$ so that the boundary value of Eq.~\eqref{eq:bare-Y} at $s=0^+-i\omega$ is $Y(0^+-i\omega)=g+iy=R^{-1}e^{ik/2}$, with real conductance $g=R^{-1}\cos(k/2)>0$. For a traveling wave $V_j=V_{\rm in}e^{-ikj}+V_{\rm out}e^{ikj}$, the current entering the bare line is $(V_0-V_1)/(-i\omega l)=Y V_{\rm out}-Y^* V_{\rm in}$. Matching the node-$0$ voltage $V_0=V_{\rm in}+V_{\rm out}=2g Z(0^+-i\omega)V_{\rm in}$ yields the exact finite-band reflection coefficient
\begin{equation}
  r(\omega) = 2g Z(0^+-i\omega) - 1 = \frac{Y^* - Y_{\rm load}}{Y + Y_{\rm load}},
  \label{eq:r-def}
\end{equation}
where $Y_{\rm load}(s)=Z(s)^{-1}-Y(s)$ is the de-embedded load admittance (Supplemental Material, Part~I, Sec.~10.1, Eqs.~(38)--(39); Part~II, Sec.~6, Eq.~(25)).

Passivity of $Y_{\rm load}$ is not automatic from subtracting two positive-real functions; it follows from the full multi-node impedance matrix $\mathbf{Z}_L(s)$ of Eq.~\eqref{eq:ham}. By Eq.~\eqref{eq:Z-lehmann} extended to arbitrary source vectors, $\mathbf{Z}_L$ is positive real and invertible in $\Re s>0$ with $x\mathbf{Z}_L(x)\to\mathsf{C}^{-1}$ as $x\to\infty$. Because the interior nodes obey linear equations and reciprocity, the inverse matrix has the exact rank-one boundary modification $\mathbf{M}_L=\mathbf{Z}_L^{-1}=s\mathsf{C}+\mathsf{K}/s+U_L(s)e_0 e_0^t$, where $\mathsf{K}$ is the open inductive Laplacian. Taking the Schur complement gives $Z_L^{-1}=sC+Y_L+U_L$ and proves that the same $U_L$ governs a remote balanced wave drive. Evaluating $\mathbf{M}_L$ on a uniform voltage vector $\mathbf{1}$ annihilates $\mathsf{K}$:
\begin{equation}
  F_L(s) = \mathbf{1}^t \mathbf{M}_L(s)\mathbf{1} = s(C+Lc) + U_L(s)
  \label{eq:uniform-V}
\end{equation}
is positive real with $\lim_{x\to\infty}F_L(x)/x=C+Lc$. In the symmetric Herglotz representation of $iF_L(-iz)$ (Ref.~\cite{Ivanenko2018}, Sec.~2.1, Eqs.~(2)--(4)), this slope at imaginary infinity is precisely the coefficient of the linear term; removing it leaves $U_L(s)$ positive real. Taking $L\to\infty$ yields $U_J=\lim U_L$ positive real ($\Re U_J\ge 0$), $Y_{\rm load}=sC+U_J$ passive, and
\begin{equation}
  1 - |r(\omega)|^2 = \frac{4g\,\Re Y_{\rm load}(0^+-i\omega)}{|Y+Y_{\rm load}|^2} \ge 0.
  \label{eq:passivity}
\end{equation}
In addition, $Z$ has no interior zeros in $\Re s>0$, and neither $Z$ nor $D_J$ carries singular spectral mass inside $(0,\omega_b)$.

To bridge the positive Laplace axis $s=x>0$ and real-frequency wave packets without unstable analytic continuation, combine Eqs.~\eqref{eq:DJ-identity} and \eqref{eq:r-def} with $t_\omega=\Im P(0^+-i\omega)/g=O(\omega)$:
\begin{equation}
  2g\Re Z = 1+\Re r, \quad
  \frac{2\Re D_J}{g(1+t_\omega^2)} = 1 - \Re\bigl(e^{2i\arctan t_\omega}r\bigr).
  \label{eq:ReZ-ReDJ}
\end{equation}
Because both $Z$ and $D_J$ have positive spectral measures, any $H\in\{Z,D_J\}$ obeys the one-sided band inequality
\begin{equation}
  \frac{1}{\Omega}\int_{\Omega/2}^{2\Omega}\Re H(0^+-i\omega)\,d\omega
  \le \frac{5\pi}{2} H(\Omega).
  \label{eq:band-pos}
\end{equation}
Using $|z-1|^2\le 2(1-\Re z)$ on the unit disk, a packet satisfying~\eqref{eq:profile-bound} obeys (Supplemental Material, Part~I, Sec.~10.2, Eq.~(42))
\begin{equation}
  \begin{aligned}
   &\int W|r-\sigma|^2\,d\omega \\
   &\quad\le \begin{cases}
    C_1 M_p R D_J(\Omega)/\varepsilon + C_2 \sup|t_\omega|^2, & \sigma=+1, \\
    C_3 M_p Z(\Omega)/(R\varepsilon), & \sigma=-1,
   \end{cases}
  \end{aligned}
  \label{eq:strict-band-bound}
\end{equation}
where the supremum is over the band and $C_1=40\pi$, $C_2=8$, and $C_3=10\pi$ once $1/(2R)\le g\le 1/R$. Thus, once we prove on the positive Laplace axis that $Z(x)\to R(1+\sigma)/2$ and $D_J(x)\to (1-\sigma)/(2R)$ as $x\downarrow 0$, Eqs.~\eqref{eq:ReZ-ReDJ} and \eqref{eq:strict-band-bound} immediately establish part~(i) of Theorem~\ref{thm:trichotomy}, including vanishing inelastic loss $\int W(1-|r|^2)\,d\omega\to 0$.

For packets narrowing faster than fixed fractional width, with half-width $B_\Omega\le\Omega/2$ and $W\le M_p/B_\Omega$, define the bounded analytic reflection function
\begin{equation}
  h(s) = \frac{1 - R Y_{\rm load}(s)}{1 + R Y_{\rm load}(s)}, \qquad
  d_\sigma(s) = 1 - \sigma\Re h(s),
  \label{eq:h-def}
\end{equation}
which satisfies $|h(s)|\le 1$, $|r(\omega)-h(0^+-i\omega)|=O(\omega/\omega_b)$ uniformly in the load, and $h(x)=2Z(x)/R-1+O(x/\omega_b)$ on $x>0$. As shown in Supplemental Material, Part~I, Sec.~13, the centered Poisson bound and the log-subharmonic inequality for $(h-\sigma)/2$ yield the exact resolution criterion
\begin{equation}
  \int W(\omega)\,|r(\omega)-\sigma|^2\,d\omega \to 0
  \;\Longleftrightarrow\;
  d_\sigma(B_\Omega - i\Omega) \to 0.
  \label{eq:exact-narrowband}
\end{equation}
Positive-axis control $d_\sigma(\Omega)\ll B_\Omega/\Omega$ is sufficient, but passivity and finite sum rules alone do not enforce pointwise real-frequency convergence: Supplemental Material, Part~I, Eq.~(51) constructs passive spectral loads with the same bare line, capacitance $C$, positive-axis endpoints, and finite sum rules that nonetheless exhibit $r\to 0$ or $r\to -\sigma$ along two sequences of exponentially narrow bands. These counterexamples are not single-cosine junctions, showing that pointwise real-frequency convergence requires information beyond passivity.

\section{Variance saturation away from criticality}
\label{sec:strict}

\subsection{Imaginary-time quadratic forms and orbit disintegration}
\label{subsec:imtime-orbit}

On an imaginary-time circle of circumference $\mathcal{B}=\hbar/(k_B T_{\rm bath})$, lift the continuous junction phase $\phi(t)=\Phi_0(t)/\varphi_0$ so that its velocity $v=\dot\phi$ obeys $\int_0^{\mathcal{B}} v(t)\,dt = 2\pi w$, $w\in\mathbb{Z}$, with uniform initial angle prior to the cosine potential. Integrating out the Gaussian bulk coordinates yields the exact endpoint path measure (Supplemental Material, Part~I, Sec.~2, Eq.~(5))
\begin{equation}
  \exp\!\left[-\tfrac12(v,\Pi_L v) + J\int_0^{\mathcal{B}}\cos\phi(t)\,dt\right],
  \label{eq:path-measure}
\end{equation}
with $\Pi_L(\xi)=(\varphi_0^2/\hbar)[C+Y_L(|\xi|)/|\xi|]$ and $\Pi_L(0)=(\varphi_0^2/\hbar)(C+Lc)$. For any smooth, compactly supported real test function $f$, the zero-temperature ($\mathcal{B}\to\infty$) velocity variance is
\begin{equation}
  \begin{aligned}
   \mathcal{V}_L(f)&=\Var\!\left(\frac{1}{2\pi}\int f(t)v(t)\,dt\right)\\
   &=\int_{\mathbb R}\frac{d\xi}{2\pi}\frac{|\xi|Z_L(|\xi|)}{2\pi R_Q}|\widehat f(\xi)|^2 .
  \end{aligned}\label{eq:V-def}
\end{equation}
By Eqs.~\eqref{eq:bare-Y}--\eqref{eq:DJ-identity} and dominated convergence, after $L\to\infty$ the rescaled probe $f_T(t)=f(t/T)$ is bounded above by its free-line limit: $\limsup_{T\to\infty}\mathcal{V}_\infty(f_T)\le\mathcal{D}_\alpha(f)$, where
\begin{equation}
  \mathcal{D}_\alpha(f) = \frac{1}{\alpha}\mathcal{D}(f), \qquad
  \mathcal{D}(f) := \frac{1}{2\pi}\int_{\mathbb{R}}|k|\,|\widehat f(k)|^2\,\frac{dk}{2\pi}.
  \label{eq:D-def}
\end{equation}
Under the stereographic map $\theta=2\arctan x$ with $f(x)=F(\theta)-F(\pi)$, conformal invariance of the Dirichlet integral gives $\mathcal{D}(f)=\sum_{n\neq 0}|n|\,|F_n|^2$ in terms of circle Fourier modes $F_n$.

To prove that $\liminf_{T\to\infty}\mathcal{V}_\infty(f_T)$ saturates $\mathcal{D}_\alpha(f)$ when $0<\alpha<1$, pick a smooth nondecreasing rise $H(t)$ from $0$ to $2\pi$ whose derivative is supported on a fixed finite time interval, with $d=\dot H/(2\pi)$, and place translates $H_i(t)=H(t-t_i)$ on nonoverlapping windows. Translating a path by $\sum_i n_i H_i(t)$ with $n$ in the neutral lattice $\Lambda=\{n\in\mathbb{Z}^m:\sum_i n_i=0\}$ preserves both winding and sector, leaving the cosine unchanged on every plateau outside the rises.

Conditioning the path measure~\eqref{eq:path-measure} on orbits modulo $\Lambda$ produces a discrete law on $\Lambda$ (Supplemental Material, Part~I, Sec.~3, Eq.~(9)):
\begin{equation}
  p(n) \propto \exp\!\left(-\tfrac12 n^t W n + u^t n\right)\prod_i w_i(n_i),
  \label{eq:orbit-law}
\end{equation}
where $W_{ij}=(2\pi)^2(d_i,\Pi_L d_j)$ and $\log w_i(k)=J\int_i\cos(\phi_*(t)+kH_i(t))\,dt$ for an arbitrary orbit representative $\phi_*$. Regardless of $\phi_*$, the centered discrete second difference obeys $\Delta^2\log w_i(k)\ge -U$ with
\begin{equation}
  U = 2J\int\bigl(1-\cos H(t)\bigr)\,dt.
  \label{eq:U-def}
\end{equation}
Set $A_U=U+4$, $a_k=[\log w_i(k+1)-\log w_i(k-1)]/2$, and $G_k(n)=\exp[a_k(n-k)-A_U(n-k)^2/2]$. Discrete convexity of $\log w_i(n)+Un^2/2$ yields $M_{nk}=w_i(k)G_k(n)/w_i(n)\le e^{-2(n-k)^2}$ with $M_{nn}=1$. Since $2\sum_{j\ge 1}e^{-2j^2}<1/2$, the Neumann inverse $r=M^{-1}\mathbf{1}$ is strictly positive ($\|r-\mathbf{1}\|_\infty<1$), expressing $w_i(n)=\sum_k r_k w_i(k)G_k(n)$ as a positive mixture of tilted Gaussians of uniform precision $A_U$.

On every orbit, $p(n)$ is therefore a positive mixture of linearly tilted lattice Gaussians of precision $W+A_U I$. For a centered lattice Gaussian of precision $P>0$ on $\Lambda$ with covariance $\Sigma(P)$, an arbitrary linear tilt cannot decrease $\Sigma(P)$ and increasing $P$ cannot increase $\Sigma(P)$~\cite{Regev2015} (Theorem~2.1, Corollary~3.2, Proposition~3.3; see also the self-contained parity-duplication proof in Supplemental Material, Part~I, Sec.~3, Eq.~(10), and the unified matrix proof in Sec.~\ref{sec:critical} below). By total variance,
\begin{equation}
  \mathcal{V}_L(f_T) \ge \tilde f^t \Sigma(P')\tilde f, \qquad
  \tilde f_i = \int d_i(t)f_T(t)\,dt,
  \label{eq:V-lower}
\end{equation}
for every precision matrix $P'\ge W+A_U I$ on $\Lambda$. Because the kinetic term controls tails uniformly on the fixed finite neutral lattice, Eq.~\eqref{eq:V-lower} passes directly to $\mathcal{B}\to\infty$ and $L\to\infty$.

\subsection{Finite ultraviolet cost and variance saturation}
\label{subsec:saturation}

Fix auxiliary parameters $\alpha<b<a<1$ (choosing $a$ outside the countable set below). Let $\Gamma_a(\theta)=-2a\log|2\sin(\theta/2)|$ be the circle logarithmic covariance (Fourier modes $a/|n|$ for $n\neq 0$), smoothly regularized at scale $h=1/N$ to $\Gamma_{a,h}$ with $\Gamma_{a,h}(0)=2a\log(1/h)+O(1)$, and subtract $(a-b)/|n|$ on modes $1\le |n|\le M$ only to define $\Gamma^*_h$ (positive for small $h$ at fixed $M$). Choose $N=\lfloor (T/t_*)^\eta\rfloor$ with $\alpha/(1-a+\alpha)<\eta<1$ and any fixed time unit $t_*>0$. Place $N$ equally spaced angles $\theta_i$ restricted to a closed arc $|\theta|\le\pi-\epsilon$, mapped to window centers $t_i=T\tan(\theta_i/2)$, and set (Supplemental Material, Part~I, Sec.~4, Eq.~(12))
\begin{equation}
  P'_{ij} = \Gamma^*_h(\theta_i-\theta_j) + D_N\delta_{ij}, \qquad
  e^{-D_N/2} = \frac{\lambda}{N}\,e^{\Gamma_{a,h}(0)/2},
  \label{eq:circle-P}
\end{equation}
with $0<\lambda<\infty$, so $D_N=2(1-a)\log N+O(1)$.

To check $P'\ge W+A_U I$ on $\Lambda$, note that modulo a common constant the bare-line part of $W_{ij}$ ($i\neq j$) is $-2\alpha\log(|t_i-t_j|/t_*)+O((1+|t_i-t_j|/t_*)^{-2})$, obtained by subtracting $2\alpha e^{-st_*}/s$ from $2\alpha RY(s)|\widehat d(s)|^2/s$ and integrating twice by parts. The identity $|\tan(\theta_i/2)-\tan(\theta_j/2)|=|\sin((\theta_i-\theta_j)/2)|/[\cos(\theta_i/2)\cos(\theta_j/2)]$ shifts $W$ relative to $\Gamma_{\alpha,h}$ by a matrix of zero quadratic form on neutral vectors, $u_i+u_j$, restoring $2\alpha\log(T/t_*)+O_\epsilon(1)$ on the diagonal. Including the local capacitive kinetic term $(2\pi)^2(\varphi_0^2 C/\hbar)\|d\|_2^2$ and $A_U=U+4$, the additional diagonal needed for $W+A_U I$ beyond $\Gamma_{\alpha,h}$ is at most $2\alpha\log[T/(Nt_*)]+2S[H]+O_\epsilon(1)$, where
\begin{equation}
  S[H] = \int\left[\frac{\hbar\dot H^2}{16 E_C} + J\bigl(1-\cos H\bigr)\right]dt
  \label{eq:rise-action}
\end{equation}
is the finite action of one $2\pi$ rise. Although $\Gamma^*_h-\Gamma_{\alpha,h}\ge 0$ on $\Lambda$, its diagonal cannot also be spent as an independent local penalty. Instead, comparing the independent penalty $D_N$ directly requires
\begin{equation}
  \bigl[(1-a)\eta - \alpha(1-\eta)\bigr]\log(T/t_*)
  > S[H] + O_{\epsilon,M,\lambda}(1).
  \label{eq:cost-beat}
\end{equation}
Because $(1-a+\alpha)\eta>\alpha$, the logarithmic prefactor is strictly positive, so Eq.~\eqref{eq:cost-beat} holds at sufficiently large $T$ for \emph{any} fixed finite barrier action $S[H]$.

The remaining step evaluates the right-hand side of~\eqref{eq:V-lower} for the auxiliary circle gas~\eqref{eq:circle-P} in the strict order of limits $T\to\infty$ ($h\downarrow 0$) at fixed $\lambda,M,\epsilon$, then $\epsilon\downarrow 0$, then $\lambda\to\infty$, then $M\to\infty$, and finally $b\downarrow\alpha$. Notice that $\lambda\to\infty$ is taken \emph{only after} continuum convergence at each fixed activity, optimizing a family of lower bounds on one fixed microscopic $\liminf_{T\to\infty}\mathcal{V}_\infty(f_T)$.

The Gaussian characteristic-function identity represents the lattice weights by a Gaussian field with a theta factor at each site; a uniform angle $u$ enforces neutrality. For the fixed-activity continuum problem compare Lacoin, Rhodes, and Vargas~\cite{Lacoin2019}, Theorems~2.4 and 2.7 ($\beta^2=2a$ in their notation). For this grid we integrate Gaussian shells to finite order to remove collapsing neutral clusters. A common spatial smoothing of two decompositions of the same covariance controls changes of coordinates, including the diagonal normal ordering (Supplemental Material, Part~I, Secs.~5--6). With the unmodified covariance, filling the gap and then taking $\lambda\to\infty$ gives a law $\mu$ by positivity of cosine correlations. Profiles bounded above and bounded away from zero give the same limit by comparison with constant profiles. Write $X$ for the mean-zero part of the field, with its constant mode absorbed into $u$.

To show that $\mu$ yields full variance saturation---rather than merely a positive lower bound---insert one unit of auxiliary angular charge $e^{iu}$ into the diffeomorphism Ward identity for complexified vector fields $v=e^{ik\theta}/i$ ($k\ge 1$). With Fourier modes $X_j=\int X(\theta)e^{-ij\theta}d\theta/(2\pi)$ ($X_0=0$) and derivation $\mathcal{D}_k X_n=(n-k)X_{n-k}$, varying the inverse covariance gives the finite identity (Supplemental Material, Part~I, Sec.~7, Eq.~(27))
\begin{equation}
  \begin{aligned}
    0 &= \mathbb{E}_\mu e^{iu}\Big[\mathcal{D}_k P - ik X_{-k} P \\
      &\hspace{1.1cm}+\frac{1}{a}\sum_{j=1}^{k-1}j(k-j)X_{-j}X_{j-k} P\Big]
  \end{aligned}
  \label{eq:ward-charged}
\end{equation}
for every polynomial cylinder function $P$. Rescaling $X_n=\sqrt{a}\,Y_n$ and inducting on level $d>0$, the matrix of negative-level operators at each level has a polynomial determinant in $\sqrt{a}$ with nonzero leading coefficient (for example, $2(1-a)$ at level~$2$). Outside a countable set of $a$ values, $\mathbb{E}_\mu[e^{iu}P_+(Y)P_-(Y)]=0$ at every equal level $d>0$, forcing the finite complex measure $\mathbb{E}_\mu[e^{iu};X\in dx]$ to equal $m\delta_0$ with $m=\mathbb E_\mu\cos u>0$ by the positive small-activity slope and monotonicity. This gives an atom
\begin{equation}
  \mu\{X=0\} \ge m > 0.
  \label{eq:atom}
\end{equation}
Next, disk automorphisms $z\mapsto(z+r)/(1+rz)$ ($r\uparrow 1$) act isometrically on the finite-Dirichlet-energy subspace and drive every nonconstant Fourier mode to zero, proving $\mu\{0<\sum_{n\neq 0}|n|\,|X_n|^2<\infty\}=0$.

Finally, on the finite grid, let $G_h$ and $G_{h,M}$ denote the unmodified and $M$-mode-modified continuous Gaussian covariances, with $W_{h,M}=\exp[-\frac12(X,(G_{h,M}^{-1}-G_h^{-1})X)]$ and $L_{h,F}=(X,G_{h,M}^{-1}F)$ for a mean-zero real trigonometric polynomial $F$ of degree at most $M$. Translating the field by $zF$ and differentiating twice gives the exact identity (Supplemental Material, Part~I, Sec.~8, Eq.~(31))
\begin{equation}
  \Var n(F) = (F,G_{h,M}^{-1}F)
  - \frac{\mathbb{E}[L_{h,F}^2 W_{h,M}]}{\mathbb{E} W_{h,M}}.
  \label{eq:grid-var}
\end{equation}
After $h\downarrow 0$, $\epsilon\downarrow 0$, and $\lambda\to\infty$, the first term becomes $b^{-1}Q_F$ ($Q_F=\sum|n|\,|F_n|^2$), the denominator is at least $m>0$ by~\eqref{eq:atom}, and with $\kappa=1/b-1/a>0$ and $E_M=\sum_{0<|n|\le M}|n|\,|X_n|^2$ the numerator integrand satisfies $0\le L_F^2 e^{-\kappa E_M/2}\le 2Q_F/(e\kappa b^2)$. It vanishes both at $X=0$ and on infinite-energy paths as $M\to\infty$, exhausting $\mu$. Dominated convergence removes the entire deficit, yielding $\liminf_{T\to\infty}\mathcal{V}_\infty(f_T)\ge b^{-1}Q_F$. Sending $b\downarrow\alpha$ and using density in the energy norm proves $\lim_{T\to\infty}\mathcal{V}_\infty(f_T)=\mathcal{D}_\alpha(f)$, hence $Z(0^+)=R$ and $D_J(0^+)=0$. For a related high-temperature invariance result on the discrete Gaussian chain, see Ref.~\cite{Garban2023}.

\subsection{Low-impedance short and exponential transmon crossover}
\label{subsec:short-transmon}

When $R<R_Q$ ($\alpha>1$), Eq.~\eqref{eq:DJ-identity} rearranges to
\begin{equation}
  \frac{Z(s)}{R_Q} = \frac{Z_0(s)}{R_Q}
  - \left(\frac{Z_0(s)}{R_Q}\right)^2 R_Q D_J(s).
  \label{eq:Z-subtract}
\end{equation}
Expanding $\exp(J\int\cos\phi\,dt)$ in signed Cooper-pair transfers $m=\sum_r q_r\delta_{t_r}$ ($q_r=\pm 1$, $\sum_r q_r=0$ after zero-mode integration) produces a positive probability law whose variance $\mathcal{T}_L(f)=\Var[m(f)]$ equals $\int\frac{d\xi}{2\pi}\frac{R_Q|\xi|D_{J,L}(|\xi|)}{2\pi}|\widehat f(\xi)|^2$. Thinning the transfer activity in imaginary time to windows and applying the same circle-gas saturation mechanism with dual logarithmic exponent $\gamma=\alpha^{-1}<1$ (using the single-window weight bound of Sec.~\ref{subsec:crit-circuit} to pay the finite curvature cost inside the diverging diagonal allowance; Supplemental Material, Part~I, Sec.~9, Eqs.~(32)--(36)) saturates the subtracted charge variance: $R_Q D_J(0^+)=\alpha$, i.e., $D_J(0^+)=1/R$. Equation~\eqref{eq:Z-subtract} then forces $Z(0^+)=0$ without postulating duality of finite junctions.

This proof also explains why a large-barrier transmon at $0<\alpha<1$ appears short-circuited over an exponentially wide frequency range. Fix $C,R,\omega_b$, set $S_0=\sqrt{8E_J/E_C}$, and scale $E_J\to\infty$ jointly with $\Omega\downarrow 0$ according to $q=\log[1/(\Omega t_*)]/S_0$ (Supplemental Material, Part~I, Secs.~11--12). Comparing with an isolated compact box proves that the packet reflects as a short whenever $\limsup q<1$, whereas optimizing the rise action~\eqref{eq:rise-action} in~\eqref{eq:cost-beat} proves an open reflection whenever $\liminf q>1/(1-\alpha)$. At $R=2R_Q$ ($\alpha=1/2$), the two sufficient slopes are $1$ and $2$. While an exact crossover slope inside $[1,1/(1-\alpha)]$ is not determined here, these bounds reconcile the exponentially slow transmon crossover~\cite{Houzet2023} and apparent finite-frequency short flows~\cite{Masuki2021,Daviet2023,Krasin2026} with the strict open asymptote at fixed finite $E_J/E_C$.

\section{A finite comparison at the critical impedance}
\label{sec:critical}

At $R=R_Q$ ($\alpha=1$), the extra penalty $(1-a)\eta-\alpha(1-\eta)$ in~\eqref{eq:cost-beat} can no longer be made positive. Instead, a single finite comparison at fixed site density keeps both complementary fluctuations strictly nonzero, requiring neither a continuum gas limit nor a strong-activity limit.

\subsection{Unified finite comparison and exact hard-core gas}
\label{subsec:finite-comparison}

Consider distinct integer sites either on the line ($d_{ij}=|i-j|$) or on an $N$-site ring with chord distance $d_{ij}=(N/\pi)|\sin(\pi(i-j)/N)|$. Define $K_{ij}=-2\log d_{ij}$ for $i\neq j$ and $K_{ii}=0$. On $\Lambda=\{n\in\mathbb{Z}^M:\sum_i n_i=0\}$, compare an actual probability law
\begin{equation}
  p(n) \propto e^{-\frac12 n^t W n + u^t n}\prod_i w_i(n_i),
  \label{eq:crit-p}
\end{equation}
having $W\le K+BI$ on $\Lambda$, $w_i>0$, $\Delta^2\log w_i(k)\ge -U$ ($B,U\ge 0$), and finite nonzero partition function, against the finite hard-core two-component logarithmic gas (no sign-ordering constraint)
\begin{equation}
  p_z(m) \propto \mathbf{1}_{m_i\in\{0,\pm 1\}}\,z^{\sum_i|m_i|}
  \prod_{i<j} d_{ij}^{\,2m_i m_j}, \qquad m\in\Lambda,
  \label{eq:crit-gas}
\end{equation}
at any fixed fugacity $0<z\le\min\{1/32,\frac12 e^{-(B+U)/2}\}$.

\begin{proposition}[Finite variance and parity comparison]
\label{prop:comparison}
For every real vector $F$, writing $n(F)=\sum_i n_i F_i$,
\begin{equation}
  \bigl|\mathbb{E}_p e^{in(F)}\bigr| \le \mathbb{E}_z e^{im(F)}, \qquad
  \Var_p n(F) \ge \Var_z m(F),
  \label{eq:comp-ineq}
\end{equation}
where the variance inequality assumes additionally that $\mathbb{E}_p|n(F)|^2<\infty$. Moreover, uniformly in the site subset,
\begin{align}
  \Var_z m(F) &\ge c_z \sum_{i<j}\frac{(F_i-F_j)^2}{d_{ij}^2},
  \label{eq:gas-var} \\
  0 < \mathbb{E}_z (-1)^{m(I)} &\le
  \exp\!\left(-z^2 \sum_{i\in I,\,j\notin I} d_{ij}^{-2}\right),
  \label{eq:gas-parity}
\end{align}
where $c_z=2z^2 e^{-64z^2}/(1+8z^2)^2$ and $m(I)=\sum_{i\in I}m_i$ for any subset $I$.
\end{proposition}

\emph{Proof sketch.}---Full proofs appear in Supplemental Material, Part~II, Secs.~2--3, Eqs.~(8)--(17). For~\eqref{eq:comp-ineq}, change variables in $p(n)p_z(m)$ to $a=n+m$ and $b=n-m$. Setting $P=K+BI$ and $\Delta=P-W\ge 0$ on $\Lambda$, the joint mass up to positive diagonal factors $D(a)D(b)$ is the entrywise (Schur) product of $e^{a^t\Delta b/4}\succeq 0$ and the tensor product of local matrices $T_i(a,b)=w_i((a+b)/2)$ for $a=b$, $z e^{B/2}w_i((a+b)/2)$ for $|a-b|=2$, and $0$ otherwise. Normalizing by its diagonal yields at most two off-diagonal entries per row, each bounded by $ze^{(B+U)/2}\le 1/2$, so $T_i\succeq 0$ by diagonal dominance. Applying Cauchy--Schwarz to $e^{\pm ia(F)/2}$ proves the characteristic bound; expanding $1-|\mathbb{E}_p e^{itn(F)}|^2$ as $t\to 0$ under the finite second-moment hypothesis gives the variance inequality. (The moment condition matters: for two adjacent sites with $W=K=0$ and $w_i(k)=(1+k^2)^{-1/2}$, $U=\log 2$ holds and the characteristic bound survives, yet $p(k,-k)\propto(1+k^2)^{-1}$ has no finite first moment.) Replacing the hard-core weights by $e^{-Dk^2/2}$ ($D\ge U+4$) gives the same proof for the unrestricted Gaussian comparison of Sec.~\ref{sec:strict}.

To prove~\eqref{eq:gas-var}--\eqref{eq:gas-parity}, we apply a finite algebraic current rotation analogous to the free-fermion solution of critical boundary conformal field theory~\cite{Callan1994} (Secs.~2--3, Eqs.~(2.23), (3.1)--(3.3)) without identifying the physical junction with free fermions. For traceless $2\times 2$ matrices $A_i$ at points $x_i$, define the multilinear fixed-point-free permutation bracket
\begin{equation}
 \begin{aligned}
 {}[A_1,\dots,A_p]&=\sum_{\pi}\sgn(\pi)\prod_{C} D(C),\\
 D(C)&=\frac{\tr(A_{i_1}\cdots A_{i_b})}{(x_{i_1}-x_{i_2})\cdots(x_{i_b}-x_{i_1})}.
 \end{aligned}
 \label{eq:bracket}
\end{equation}
Here $C=(i_1\cdots i_b)$ runs over the cycles of $\pi$. For equally many positive and negative charges, inserting $E_+=e_{12}$ and $E_-=e_{21}$ gives the square of the Cauchy determinant $(\det D)^2=\prod_{i<j}(x_i-x_j)^{2m_i m_j}$, with $D_{ij}=1/(x_i-x_j)$ from positive to negative sites. (Stereographic coordinates $x_i=\tan[\pi(i-i_0)/N]$ with weights $a_i=(\pi/N)\sec^2[\pi(i-i_0)/N]$ yield the ring chord kernel). A rotation around $Y_*=i(E_+-E_-)$ conjugates $X=E_++E_-$ into $H=\operatorname{diag}(1,-1)$. Because $H$-insertions have only double poles at two-cycles and commutators at longer cycles, the zero-field partition function on the site set $S$ reduces to a sum over disjoint matchings
\begin{equation}
  \mathcal{Z}(S) = \sum_{\mathcal{M}\text{ on }S}
  \prod_{\{k,l\}\in\mathcal{M}}\frac{2z^2}{d_{kl}^2}.
  \label{eq:matching-Z}
\end{equation}
In the characteristic function, each occupied site carries $z(e^{iF_i}E_++e^{-iF_i}E_-)$. Differentiating at $F=0$ at distinct $i,j$ inserts $zY_*$ twice, yielding $E_+,E_-$ at $i,j$ and multiplying each unmatched $H_k$ on $S'=S\setminus\{i,j\}$ by $h_k=\pm 2[(x_k-x_i)^{-1}-(x_k-x_j)^{-1}]$ (multiplied by $a_k$ on the ring), which obeys $\sum_{k\neq i,j}h_k^2\le 64$. Thus
\begin{align}
  -\mathbb{E}_z m_i m_j &= \frac{2z^2}{d_{ij}^2\mathcal{Z}(S)}
  \sum_{\mathcal{M}\text{ on }S'}
  \left(\prod_{\{k,l\}\in\mathcal{M}}\frac{2z^2}{d_{kl}^2}\right) \nonumber \\
  &\quad\times \frac{\prod_{k\text{ free}}(1+zh_k)+\prod_{k\text{ free}}(1-zh_k)}{2}.
  \label{eq:pair-corr}
\end{align}
Bounding the arithmetic mean from below by the geometric mean ($\ge e^{-64z^2}$) and using the single-vertex deletion ratio $\le 1+8z^2$ gives $-\mathbb{E}_z m_i m_j\ge c_z/d_{ij}^2$, proving~\eqref{eq:gas-var} by neutrality. For $F=\pi\mathbf{1}_I$, the rotation instead flips the sign of matching edges crossing the cut between $I$ and $I^c$. Scaling those crossing edges by $v\in[-1,1]$, induction keeps every vertex-deletion ratio in $[1/2,3/2]$; integrating $\partial_v\log\mathcal{Z}_v$ gives~\eqref{eq:gas-parity}. $\square$

\subsection{Both circuit fluctuations at fixed density}
\label{subsec:crit-circuit}

Fix a time spacing $a_t>0$ independent of $T$ and take consecutive sites $t_i=i a_t$. Smearing $K$ by a smooth density of width $<1/3$ shows $K\ge -B_0 I$ on $\Lambda$, so $\lambda K+O_{\rm op}(1)\le K+BI$ whenever $0<\lambda\le 1$ (Supplemental Material, Part~II, Sec.~4).

\emph{Phase-slip fluctuation ($\alpha\le 1$).}---Using nonoverlapping $2\pi$-rises $H_r$ of width $w<a_t/2$, the orbit law~\eqref{eq:orbit-law} has $W=\alpha K+O_{\rm op}(1)\le K+B_v I$ and finite $U$, yielding a fixed $z_v>0$ in Proposition~\ref{prop:comparison}. Taking all sites $|t_i|\le K_* T$, first $T\to\infty$ then $K_*\to\infty$, the Riemann sum in~\eqref{eq:gas-var} converges via $\int_{x<y}(f(x)-f(y))^2(x-y)^{-2}dx\,dy=2\pi^2\mathcal{D}(f)$ to give
\begin{equation}
  \liminf_{T\to\infty}\mathcal{V}_\infty(f_T) \ge p_v \mathcal{D}(f), \qquad
  p_v = 2\pi^2 c_{z_v} > 0.
  \label{eq:V-crit-lower}
\end{equation}

\emph{Pair-transfer fluctuation ($\alpha\ge 1$, $\gamma=1/\alpha\le 1$).}---In the positive pair-transfer expansion, thinning the activity and increasing the quadratic penalty both lower the variance and raise the real characteristic function, as proved by duplicating the point gas into $m_\pm=m_1\pm m_2$ (Supplemental Material, Part~II, Sec.~4.2). Retain activity only on windows $t_i+[0,w]$ ($0<w<a_t/2$), with net window integer $n_i=m_i([0,w])$ and local tail count $b_i(x)=m_i([x,w])$, so $m(f)=\sum_i n_i f(t_i)+\sum_i\int_0^w b_i(x)f'(t_i+x)\,dx$.

The bare transfer interaction $G(m,m)$ has point kernel
\begin{equation}
  K_0(t) = \frac{2}{R_Q}\int_0^\infty (\cos st - 1)Z_0(s)\,\frac{ds}{s},
  \label{eq:K0-def}
\end{equation}
whose point matrix is $\gamma K+O_{\rm op}(1)$ and whose derivative satisfies $K_0'(t)=-2\gamma/t+O(t^{-2})$. Here the fixed site density is essential: taking absolute row sums of the mixed $n$--$b$ coupling would diverge logarithmically with the number of sites. Instead, $K_0'((i-j)a_t+x)$ decomposes into the signed discrete Hilbert transform $-2\gamma/[a_t(i-j)]$ (whose $\ell^2$ operator norm is at most $2\pi\gamma/a_t$) plus a matrix of bounded absolute row and column sums. By Cauchy--Schwarz, the mixed term is $O(\|n\|_2\|b\|)$ and is absorbed without changing the logarithmic coefficient:
\begin{equation}
  G(m,m) \le n^t(K + B_t I)n + A_0\|b\|^2, \qquad K+B_t I \ge I.
  \label{eq:G-bound}
\end{equation}
Integrating out the continuous event times at fixed net integers $n_i$ leaves independent single-window weights $d_k=d_k(w)$ governed by the exact last-jump recurrence (with $j=J/2$, $\beta_d=A_0/2$)
\begin{equation}
  \dot d_k = j(d_{k-1}+d_{k+1}) - \beta_d k^2 d_k, \qquad d_k(0)=\delta_{k0}.
  \label{eq:dk-rec}
\end{equation}
Comparing~\eqref{eq:dk-rec} with $r_k=(j/\beta_d)^{|k|}/(|k|!)^2$ yields $c_w r_k\le d_k\le C_w r_k$, where $C_w=e^{2j^2 w/\beta_d}$ and $c_w=\Pr(\sum_{p\ge 1}X_p\le w)>0$ for independent $X_p\sim\mathrm{Exp}(\beta_d p^2)$ (Supplemental Material, Part~II, Sec.~4.2, Eqs.~(21)--(22)). This supplies a finite discrete log-curvature bound $U_t$ and hence a fixed $z_t>0$ in Proposition~\ref{prop:comparison}. Meanwhile, realizing the two blocks of~\eqref{eq:G-bound} via auxiliary Gaussian fields shows that the residual $\sum_i\int_0^w b_i(x)f_T'(t_i+x)\,dx$ has variance at most $\sum_i\int_0^w|f_T'|^2/A_0=O(T^{-1})$. Subtracting standard deviations therefore yields
\begin{equation}
  \liminf_{T\to\infty}\mathcal{T}_\infty(f_T) \ge p_t \mathcal{D}(f), \qquad
  p_t = 2\pi^2 c_{z_t} > 0.
  \label{eq:T-crit-lower}
\end{equation}

\subsection{Critical port separation}
\label{subsec:crit-port}

For $H\in\{Z,D_J\}$, the positive spectral measure gives $|xH'(x)|\le H(x)$, making rescalings $H(sx)$ equicontinuous on compact positive intervals. Localizing Eqs.~\eqref{eq:V-crit-lower} and \eqref{eq:T-crit-lower} via density of compact time probes and combining with $Z/R_Q + R_Q D_J = 1+O(x)$ at $R=R_Q$ yields (Supplemental Material, Part~II, Sec.~5, Eq.~(24))
\begin{equation}
  0 < p_v \le \liminf_{x\downarrow 0}\frac{Z(x)}{R_Q}
  \le \limsup_{x\downarrow 0}\frac{Z(x)}{R_Q} \le 1 - p_t < 1.
  \label{eq:crit-axis}
\end{equation}
The constants $p_v,p_t$ are explicit positive lower bounds rather than exact mobilities: as $J\downarrow 0$ at fixed $C,l,c$, $z_t\propto J$ gives a gap from the open endpoint of at least a positive constant times $J^2$, while at large $E_J/E_C$, optimizing $H_r$ toward $4\arctan\exp(\sqrt{8E_J E_C}\,t/\hbar)$ gives $B_v+U\le 2(1+\epsilon)\sqrt{8E_J/E_C}+O_\epsilon(1)$, ensuring a positive (though exponentially small) $p_v$. Off criticality, the single valid bound~\eqref{eq:V-crit-lower} or~\eqref{eq:T-crit-lower} independently rules out a short for $R>R_Q$ and an open for $R<R_Q$, without invoking Sec.~\ref{sec:strict}.

To pass from~\eqref{eq:crit-axis} to traveling wave packets, fix $0<\varepsilon<1/2$, a profile bound~\eqref{eq:profile-bound}, and $b_p=4\varepsilon/(13\pi M_p)$. On $[\Omega(1-\varepsilon),\Omega(1+\varepsilon)]$, the Poisson kernel at $s=\Omega$ dominates $b_p W(\omega)\,d\omega$. For any unit complex number $|u|=1$, applying the subharmonic inequality to $\log|[h(s)-u]/2|\le 0$ and Jensen's inequality gives (Supplemental Material, Part~II, Sec.~6, Eq.~(26))
\begin{equation}
  |h(\Omega) - u| \le 2\left(
    \frac{1}{4}\int W(\omega)\,|h(0^+-i\omega)-u|^2\,d\omega
  \right)^{b_p/2}.
  \label{eq:subharm}
\end{equation}
With $p=\min(p_v,p_t)$, Eq.~\eqref{eq:crit-axis} gives $\liminf_{\Omega\downarrow 0}|h(\Omega)-u|\ge 2p$ uniformly in $u$ (since $h(\Omega)$ is real and differs from $2Z(\Omega)/R_Q-1$ by $O(\Omega/\omega_b)$). Replacing $h$ by $r$ up to $O(\Omega/\omega_b)$ proves~\eqref{eq:crit-norm}, and optimizing $u$ in $|r-u|^2\le 2[1-\Re(\bar u r)]$ proves~\eqref{eq:crit-amp}, completing Theorem~\ref{thm:trichotomy}.

Finally, Supplemental Material, Part~II, Sec.~6 connects~\eqref{eq:crit-axis} to a possible \emph{iterated} narrowband amplitude: if $Z(x)/R_Q\to\mu$, every regular rescaled overlap tends to $2\mu-1$; conversely, if the complex mean of $r$ over every sufficiently small fixed symmetric fractional interval converges as $\Omega\downarrow 0$, weak-star boundary uniqueness forces the scaling limit of $h$ to be a real constant lying in $[2p_v-1,1-2p_t]$.

\section{Noise Octaves, Finite-Length Ground States, and Switches}
\label{sec:observables}

The same inequalities constrain three independent probes that require no incident microwave packet.

\subsection{Equilibrium noise octaves}
\label{subsec:noise}

Define the positive-frequency ground-state noise spectrum $S_X^>(\omega)=\int dt\,e^{i\omega t}\langle X(t)X(0)\rangle_c$. From Eqs.~\eqref{eq:Z-lehmann}--\eqref{eq:DJ-identity}, for $\omega>0$,
\begin{equation}
 \begin{aligned}
 S_V^>(\omega)&=2\hbar\omega\Re Z(0^+-i\omega),\\
 S_{I_J}^>(\omega)&=2\hbar\omega\Re D_J(0^+-i\omega).
 \end{aligned}\label{eq:lehmann-noise}
\end{equation}
In~\eqref{eq:ham}, charge conservation reads $\dot Q_\Sigma=-I_J$, so defining $S_{N_\Sigma}^>(\omega)=S_{I_J}^>(\omega)/[(2e)^2\omega^2]$ via finite-line limits on positive-frequency bands directly measures the transition strength of transferred Cooper pairs (unlike the outgoing photon distribution of Ref.~\cite{Burshtein2023} or two-lead heat current of Ref.~\cite{LevyYeyati2024}).

For any fixed ratio $d>1$, taking $L\to\infty$ then $\Omega\downarrow 0$, Eqs.~\eqref{eq:ReZ-ReDJ}--\eqref{eq:strict-band-bound} give on the strict half-axes $R\neq R_Q$ (Supplemental Material, Part~I, Sec.~10.2, Eq.~(43))
\begin{align}
  \int_\Omega^{d\Omega} S_{N_\Sigma}^>(\omega)\,\frac{d\omega}{2\pi}
  &\longrightarrow \frac{\alpha}{2\pi^2}\,\frac{1-\sigma}{2}\log d,
  \label{eq:noise-charge} \\
  \int_\Omega^{d\Omega}\frac{S_V^>(\omega)}{\varphi_0^2\omega^2}\,\frac{d\omega}{2\pi}
  &\longrightarrow \frac{2}{\alpha}\,\frac{1+\sigma}{2}\log d.
  \label{eq:noise-voltage}
\end{align}
As a quantitative benchmark at $R=2R_Q$ ($\alpha=1/2$) per octave ($d=2$), the open response yields $0$ and $4\log 2\approx 2.772589$, whereas a putative short circuit at the same impedance would yield $\log 2/(4\pi^2)\approx 0.017558$ and $0$. These numbers need neither phase calibration nor crossover fits.

Normalize the two octave weights by the respective open and short values: 
\begin{equation}
  \begin{aligned}
  v_o &= \frac{\alpha}{2\log 2}\int_{\Omega}^{2\Omega}
  \frac{S_V^>(\omega)}{\varphi_0^2\omega^2}\,\frac{d\omega}{2\pi}, \\
  t_o &= \frac{2\pi^2}{\alpha\log 2}\int_{\Omega}^{2\Omega}
  S_{N_\Sigma}^>(\omega)\,\frac{d\omega}{2\pi}.
  \end{aligned}\label{eq:octave-weights}
\end{equation}
Equations~\eqref{eq:noise-charge} and \eqref{eq:noise-voltage} give $(v_o,t_o)\to(0,1)$ for $R<R_Q$ and $(1,0)$ for $R>R_Q$. At $R=R_Q$, taking $W(\omega)=(\omega\log 2)^{-1}$ on this octave centered at $\frac32\Omega$ gives $\varepsilon=1/3$, $M_p=(2\log 2)^{-1}$, and $b_o=8\log 2/(39\pi)$. Equations~\eqref{eq:ReZ-ReDJ} and~\eqref{eq:crit-norm} then imply (Supplemental Material, Part~II, Sec.~6, Eq.~(28))
\begin{equation}
  v_o + t_o = 1 + o(1), \qquad
  \liminf_{\Omega\downarrow 0}\min(v_o,t_o) \ge p^{2/b_o} > 0,
  \label{eq:crit-octaves}
\end{equation}
as illustrated schematically in Fig.~\ref{fig:port}(b).

\subsection{Finite-length ground states and switches}
\label{subsec:finite-line}

For a finite $L$-cell ladder~\eqref{eq:ham}, uniform control of the positive Laplace frequencies between the finite-size scale and $\omega_b$ fixes the ground-state variance of $N_\Sigma$---the integer momentum conjugate to common flux translation, distinct from the charge on a single capacitor in the flux gauge (Supplemental Material, Part~I, Sec.~14, Eqs.~(52)--(56); Part~II, Sec.~7.2):
\begin{equation}
  \lim_{L\to\infty}\frac{\Var_{0,L} N_\Sigma}{\log L} =
  \begin{cases}
    0, & R > R_Q, \\
    R_Q/(2\pi^2 R), & R < R_Q,
  \end{cases}
  \label{eq:finite-var}
\end{equation}
while at $R=R_Q$ both $\liminf$ and $\limsup$ of $\Var_{0,L} N_\Sigma/\log L$ remain strictly inside $(0,1/(2\pi^2))$. On the high-impedance side, Eq.~\eqref{eq:finite-var} permits a nonzero variance and even sublogarithmic growth. The distinct size sensitivity of $\Var_{0,L} N_\Sigma$ was observed by exact diagonalization in Ref.~\cite{Giacomelli2023} (Fig.~4c, p.~5); Eq.~\eqref{eq:finite-var} establishes its exact coefficient for every fixed finite barrier. Moreover, applying the parity cut bound~\eqref{eq:gas-parity} to the pair-transfer gas shows that for every $\alpha\ge 1$ ($R\le R_Q$), the ground-state probabilities $P_{\rm even}$ and $P_{\rm odd}$ of even and odd $N_\Sigma$ converge to $1/2$ with a power-law error in $L$ (a balance that a diverging variance alone cannot guarantee).

Finally, consider two separate sudden switches starting from the zero-offset ground state of the $L$-cell circuit at $R=R_Q$: (a)~suddenly adding an offset charge $e$ at node~$0$ in~\eqref{eq:ham}, or (b)~reversing the sign of the Josephson coupling, $E_J\to -E_J$. The Laplace transforms of the two work distributions are a half-angle phase increment and a pair-count parity correlator, respectively (Supplemental Material, Part~II, Eqs.~(41)--(42)). Under \emph{either} switch, the probability to finish in the final ground space vanishes as $L\to\infty$ with a power-law upper bound in $L$. For switch~(a), the ground-state energy shift is at most $e^2/[2(C+Lc)]$, so a vanishing energy cost coexists with an orthogonality catastrophe. For switch~(b), the ground-state overlap probability equals $(P_{\rm even}-P_{\rm odd})^2$ identically. Neither switch is needed to perform the microwave reflection experiment.

\section{Lifted Well-Parity Bound in the Ohmic Models of Capone \emph{et al.}}
\label{sec:parity}

\begin{table*}[t]
  \caption{Fixed-step Ohmic action of Capone \emph{et al.}~\cite{Capone2026}, Eq.~(S3). We compare the fixed couplings and jumps of their Fig.~1 with the fits of their Fig.~2 at $\bar\beta=50000$. Equation~\eqref{eq:compat} requires $A=m_c^2=\Psi_c/\alpha_*$ and $B\ge m_c^2/2$ for a common asymptote. The normalized first-mode mobility $\mu_1$ is evaluated as $N\to\infty$ at each fixed $\alpha_*$.}
  \label{tab:capone}
  \begin{ruledtabular}
  \begin{tabular}{cccccccc}
   $E_J/E_C^{\rm C}$ & $\alpha_*$ & $\Psi_c$ & $m_c^2$ & $\lim\mu_1$ & $B_{\min}$ & Fitted $A$ & Fitted $B$ \\
    \hline
    $0.4$ & $1.147$ & $1.001$ & $0.87271$ & $0$ & $0.43636$ & $0.8846$ & $0.168$ \\
    $0.5$ & $1.104$ & $1.000$ & $0.90580$ & $0$ & $0.45290$ & $0.91685$ & $0.220$ \\
    $0.6$ & $1.070$ & $0.995$ & $0.92991$ & $0$ & $0.46495$ & $0.9334$ & $0.362$ \\
    $0.7$ & $1.037$ & $0.981$ & $0.94600$ & $0$ & $0.47300$ & $0.9317$ & $1.09$ \\
  \end{tabular}
  \end{ruledtabular}
\end{table*}

Capone \emph{et al.}~\cite{Capone2026} (Eqs.~(10)--(11), Figs.~1--2, and Supplemental Material Eqs.~(S1)--(S5)) studied an extended real phase $\phi(\tau)$ on a thermal circle of length $\beta\hbar$ with Ohmic dissipation and introduced the discontinuous binary well sign $S(\tau)=\sgn\cos[\phi(\tau)/2]$ together with its two-time average $m^2$. Because a single $S(\tau)$ changes sign under a global $2\pi$ translation, it is a lifted covering-line observable rather than a zero-offset port operator; it also differs from both a single half-angle harmonic $e^{i[\phi(\tau)-\phi(0)]/2}$~\cite{Lukyanov2007} and the parity of $N_\Sigma$. Nevertheless, once one global period is divided out with no confining wall breaking periodicity, the lifted two-time correlator $C_S(r)=\langle S(0)S(r)\rangle$ and its average $m_N^2$ are well defined and directly amenable to Proposition~\ref{prop:comparison}.

We match the conventions of Ref.~\cite{Capone2026} ($E_C^{\rm C}=4E_C$, $\Phi_{\rm per}=h/(2e)=2\pi\varphi_0$). Direct oscillator elimination and thermal-kernel integration both give the dimensionless continuous-time Ohmic coefficient $\alpha/(8\pi^2)$ on the full double integral; Eq.~(S15) as printed on that domain in Ref.~\cite{Capone2026} is twice as large, while the unordered pairs in Eq.~(S3) and the frequency form in Eqs.~(S17)--(S18) agree with Eqs.~(3)--(6) of the main text. We use the consistent normalization throughout (Supplemental Material, Part~II, Eq.~(43)).

\subsection{Well parity and low-frequency mobility}
\label{subsec:parity-bound}

Consider the discrete action in Ref.~\cite{Capone2026}, Eq.~(S3), with $N=\beta\hbar/\Delta\tau$ slices. Translate the phases by $2\pi h_i$ with integer heights $h_i$. The cosine is unchanged, and $S(\tau_i)$ acquires the sign $(-1)^{h_i}$. The \emph{jumps} $n_i=h_i-h_{i-1}$ belong to $\Lambda$. At $\alpha=1$ their precision equals the chord kernel $K$ up to a bounded operator. Restrict jumps to $M$ bonds on each side of one insertion, with $M\le\min\{r,N-r,N/4\}$ and $(\alpha-1)_+M\le1$, where $r$ is the separation. The extra precision from above is $O((\alpha-1)_+M)$; from below the upper comparison follows from the lower bound on $K$. This keeps a uniform $z>0$. The pair of well signs tests the parity across the cut. Its exponent in Eq.~\eqref{eq:gas-parity} has magnitude at least $z^2\log(1+M)$. Averaging over separations yields (Supplemental Material, Part~II, Sec.~8)
\begin{equation}
  0 \le m_N^2 \le C_s\Bigl\{N^{-\eta_s} + \bigl[(\alpha-1)_+\bigr]^{\eta_s}\Bigr\},
  \qquad \eta_s > 0,
  \label{eq:parity-bound}
\end{equation}
with constants $C_s,\eta_s>0$ uniform near $\alpha=1$ at fixed step $\Delta\tau$ and cutoff. At $\alpha=1$, Eq.~\eqref{eq:parity-bound} excludes both a nonzero plateau and a leading inverse-logarithmic decay; concurrently, Eq.~\eqref{eq:gas-var} forces the mean-square phase roughness to diverge logarithmically with lower and upper logarithmic slopes strictly between zero and the free value (Supplemental Material, Part~II, Sec.~8, Eq.~(38a); cf.~Ref.~\cite{Lukyanov2007}, Sec.~5, Eqs.~(5.9)--(5.12)). For the printed discrete step, the conservative analytic exponent in Supplemental Material, Part~II, Sec.~8.4 is $4.28\times 10^{-16}$, serving to distinguish asymptotic limits rather than to locate the onset of finite-temperature scaling. Replacing sharp slice jumps by smooth rises of fixed physical duration proves the continuous-time analog of~\eqref{eq:parity-bound}, with $N$ replaced by $\beta\hbar$ in fixed time units and a positive exponent (Supplemental Material, Part~II, Eq.~(45)).

Equation~\eqref{eq:parity-bound} translates directly into the plotting variable of Fig.~1 in Ref.~\cite{Capone2026}. With $\bar\beta=\beta E_C^{\rm C}$, $\Psi=\alpha m^2$, and any proposed jump $\Psi_c$ bounded away from zero, along \emph{every} sequence $\alpha_N\to 1$ as $\beta\to\infty$ (including from above), $\Psi\to 0$ and
\begin{equation}
  G = \frac{1}{\Psi/\Psi_c - 1} - 2\log\bar\beta
  = -1 - 2\log\bar\beta + o(1).
  \label{eq:G-asymptote}
\end{equation}
Doubling $\bar\beta$ therefore shifts $G$ by $-2\log 2\approx -1.38629$ asymptotically, rather than producing a plateau (zero shift). A finite jump of $m^2$ at $\alpha=1$ is incompatible with both the discrete and continuous Ohmic actions.

Separately, applying the subcritical variance saturation of Sec.~\ref{sec:strict} directly to the printed discrete ring action of Ref.~\cite{Capone2026}, Eq.~(S3) (retaining its actual ring kernel and Bessel weights), fixes its linear-response boundary strictly at $\alpha=1$ (Supplemental Material, Part~II, Sec.~9, Eq.~(40)). Here mobility is the variance of a nonzero phase Fourier mode divided by its free variance. At every fixed $\alpha>1$---including the four shifted couplings highlighted in Fig.~1 of Ref.~\cite{Capone2026} (Table~\ref{tab:capone})---the asymptotic first-mode mobility vanishes, and intermediate-scale comparison with the positive transfer spectrum extends vanishing mobility to every nonzero Matsubara wave number tending to zero (Supplemental Material, Part~II, Eq.~(49)). At those four fixed couplings the phase variance grows as $o(\log N)$, which is weaker than convergence to a finite width.

\subsection{Asymptotic compatibility and the open parity question}
\label{subsec:compat-open}

Without assuming that a parity transition and the mobility boundary coincide, one can test whether Figs.~1 and~2 of Ref.~\cite{Capone2026} admit a common asymptote at the same fixed coupling $\alpha_*$. Because the discrete action Eq.~(S3) has a positive transfer operator, the well-sign correlator $C_S(r)$ is decreasing and convex on the first half of the thermal circle. If at a fixed $\alpha_*$ the quantity $G$ in Fig.~1 remains bounded (forcing $m_N^2\to\Psi_c/\alpha_*$) and the Fig.~2 ansatz $C_S(r)=A+B/(\log r+C_0)+o(1/\log r)$ holds along every intermediate sequence $r\to\infty$ with $r/N\to 0$, then discarding short end arcs by monotonicity and bounding the minimum from below by a secant through two intermediate separations via convexity forces (Supplemental Material, Part~II, Eqs.~(46) and~(50)--(51))
\begin{equation}
  A = \frac{\Psi_c}{\alpha_*}, \qquad B \ge \frac{A}{2}.
  \label{eq:compat}
\end{equation}
As summarized in Table~\ref{tab:capone}, the reported Fig.~2 central parameters fall below $B_{\min}=m_c^2/2$ in the first three panels and below $A=m_c^2$ in the fourth; in addition, Appendix~B Fig.~4 of Ref.~\cite{Capone2026} reuses $\Psi_c$ to extract the asymptotes $1.1436(7)$, $1.102(1)$, $1.0770(7)$, and $1.063(2)$, the last differing from the Fig.~1 value $1.037$. These comparisons concern a common asymptote under the stated remainder condition; Fig.~2 itself uses one fixed $\bar\beta=50000$.

Could a separate binary well-parity transition still occur strictly above $\alpha=1$ in Eq.~(S3)? While our results lock the linear-response boundary to $\alpha=1$ and rule out a jump at $\alpha=1$, they leave the displaced parity question in $\alpha>1$ open. Indeed, Supplemental Material, Part~II, Sec.~14 constructs an explicit positive-spectrum Gaussian family having zero limiting mobility, $o(\log N)$ phase variance, and a displaced binary parity jump, proving that vanishing mobility and sublogarithmic width alone cannot rule out a parity transition inside $\alpha>1$ for the actual cosine. Finally, we note that our logarithmic bound does not transfer to the $4\pi$-periodic quasiparticle interaction model of Ref.~\cite{CaponeQP2026} (Eqs.~(1)--(5)), where a $4\pi$ plateau is invisible to the retarded kernel, whereas in the quadratic Ohmic action Eq.~(S3) a $4\pi$ plateau costs four times the $2\pi$ action.

\section{Conclusion}
\label{sec:conclusion}

For a finite Josephson barrier and fixed relative bandwidth, the infrared voltage waveform approaches the incident waveform for $R>R_Q$ and its negative for $R<R_Q$. The sufficient frequency scales for a transmon with $R>R_Q$ separate an apparent short from this asymptotic open response. At $R=R_Q$, phase and pair-transfer fluctuations survive simultaneously, keeping the incident-mode overlap strictly inside the unit disk.

At critical impedance the existence and parameter dependence of a limiting complex amplitude remain open, as does pointwise convergence beyond the packet criterion~\eqref{eq:exact-narrowband}. For the separate Ohmic thermal-circle problem the unresolved question is whether well parity can order at a displaced coupling $\alpha>1$.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820336/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820336}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.
\end{acknowledgments}

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.

\end{document}